\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Convergent operator products for planar random-cluster connectivities},pdfauthor={Yan Ru Pei},pdfkeywords={conformal field theory, critical phenomena, random-cluster model}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}

\newcommand{\bL}{\overline L}

\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\title{\bfseries Convergent operator products for planar\\random-cluster connectivities}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a convergent summation of radial operator products for
ordinary planar random-cluster connectivities on a fixed finite
tree of separated discs. Each approximation retains the low
rates exactly and uses finitely many higher ones. Its error is
exponentially small in the cutoff, uniformly when different
separations grow at unrelated speeds. The proof uses a product
domain of complex logarithmic times and smooth overlapping
windows. Derivatives of the windows account for logarithmic
terms. We give a local criterion for the product estimate, a
finite-dimensional formula at each grade, and a uniqueness
result on the connected configuration space. The summation
does not require a positive Hilbert space metric.
\end{abstract}

\section{The distinction between expansion and convergence}

Suppose a cluster of marked points shrinks by \(e^{-t}\).
Even knowing the power and logarithmic terms to every finite
order need not give the function at any fixed \(t\). A remainder
flat at infinity is invisible to all of them. With two colliding
groups a further difficulty appears. For \(u=e^{-t}, v=e^{-s}\)
the function
\[
                     \exp[-\log^2(u+v)]
\]
is flat at the corner. At fixed positive \(v\) it is analytic
in \(u\) on \(|u|<v\). The radius of this continuation goes
to zero with \(v\). The same holds in the other direction.
Thus one needs a simultaneous estimate to sum independent
collision parameters on a common region.

We study finite marked partitions of the critical square-lattice
random-cluster model, \(1\le q<4\). The lattice limit is taken
at separated points. An ordinary connectivity density is the
limit for a specified partition of the marks into clusters,
in the normalization giving \(P_{12}=|z_1-z_2|^{-2d}\)
\cite[Theorem~3.1]{P}, where
\[
  \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)},\qquad
  d=\frac{(8-\kappa)(3\kappa-8)}{32\kappa}.
\]
Every block of the full partition has size at least two. The
partition is fixed globally. Summation over coarsenings gives
a test in which the designated blocks may merge.

Convergence of operator products has a Hilbert space formulation
in unitary theories \cite{PR} and an algebraic formulation with
chiral finiteness conditions \cite{MO}. Questions of channel
multiplicity and geometric gluing arise also in loop-model
expansions \cite{C}. Here we work directly on completed scalar
probabilities. The ordinary radial coefficients of \cite{R} have
finite rank at each grade. Our concern is the passage from
coefficients to values, including when a coefficient is a
polynomial in logarithmic time.

\subsection{Disc coordinates and the result}

Use a finite rooted tree of similarity charts. Each child has a
slot in its parent with map
\[
              z\longmapsto p_e+b_e e^{-t_e+\ii\theta_e}z ,
              \qquad b_e\ne0.
\]
At \(t_e=0\) the closed child discs have positive clearance
from each other, from the marks of the parent, and from the rim
where one is present. Angles are relative to the parent. A group
is a child slot or one of the vertex's own marks. Require at least
two groups per vertex and at least two marks on either side of
each internal cut. We call such a tree stable. Positions \(z_i\)
are obtained by composition and \(s_i\) is the product of the
absolute similarity ratios on the path to \(i\). Set
\[
                  F(\mathbf t)=\prod_i s_i^d\,
                  P(z_1,\ldots,z_m).
\]
Angles and the remaining shapes range over compact sets with
slack in the stated clearances.

For one variable write a real expansion through \(H\) as
\begin{equation}\label{exp}
 F(t)=\sum_{\rho<H}\sum_{j=0}^{d_\rho}a_{\rho j}
                  t^j e^{-\rho t}+O_H(e^{-Ht}).
\end{equation}
The coefficients may depend on all passive variables.
Use arbitrarily large admissible \(H\) off the rates. In each
slot the nonnegative real rates are locally finite and the
logarithmic degrees finite, with common bounds on each bounded
rate interval. The angular dependence at a fixed rate has finite
Fourier support. We use uniform real boundedness and uniform
finite-order remainders with the other times real and late.

\begin{theorem}[Summation on a tree]\label{thm}
Suppose the ordinary density in these frames has the expansions
\eqref{exp} and extends holomorphically to the product
\begin{equation}\label{domain}
  z_e=x_e+\ii y_e,\qquad x_e>T_*+2\log(2+|y_e|),
\end{equation}
where
\begin{equation}\label{type}
 |F(\mathbf z)|\le C\exp\left(C\sum_e
           [x_e+\log^2(2+|y_e|)]\right).
\end{equation}
For the windows of Section~\ref{win}, apply in each slot the
finite operation
\begin{equation}\label{winop}
 Q_N F(t)=\sum_{\rho,j} a_{\rho j}
        (-\partial_\rho)^j[e^{-\rho t}\varphi_N(\rho)] .
\end{equation}
The operations in different slots commute, with coefficients
given by successive real extractions. For all sufficiently late
times, independently in each slot, the error satisfies
\begin{equation}\label{error}
 \left|F-\prod_e Q_{N_e}^{(e)}F\right|
 \le C_h\left\{\prod_e[1+\epsilon_{N_e}(t_e)]-1\right\},
 \qquad \epsilon_N(t)=e^{2\Re t}(C_1e^{-\Re t})^N .
\end{equation}
Here \(h\) is the number of edges. The estimate holds on every
fixed bounded imaginary strip with adjusted constants. The series
of finite bands obtained by taking dyadic differences converges
normally there, in rectangular, iterated or arbitrary band order.
\end{theorem}

Section~\ref{local} gives sufficient local bounds for the product
hypothesis. Sections~\ref{win}--\ref{faces} prove the summation
theorem. Section~\ref{interpret} identifies the finite products
on the tested quotient. The assertion concerns a fixed number of
insertions and a fixed tree. It provides no estimate uniform in
the number of marks.

\section{A local criterion for the product domain}\label{local}

We spell out how estimates for stopped discs can be composed.
This also specifies the additional analytic input beyond finite
radial rank. The variables analytically continued are expectations.
The stopped explorations and connectivity decisions are made in
real geometry.

Use a representative leaf for each group and two representatives
from different groups as anchors at a vertex. Record differences
of representative positions in units of the product of similarities
down to their common vertex. Before pinning the anchors this is
an invertible linear change in the free positions at positive
real ratios. For a univalent transition \(f\) the transported
difference is controlled by
\[
          \frac{f(u+sv)-f(u)}s
                  =v\int_0^1 f'(u+\lambda sv)\,\dd\lambda .
\]
This removes every small denominator associated with a descendant
scale. On compact inner patches distortion bounds give uniform
bounds on the right and its derivatives. To handle real analytic
quantities use the corresponding reflected factors with independent
analytic variables. Ratios stay fixed in this change of frame.

Here is a convenient formulation of the local estimates. A
section means the value of the remaining test after fixing the
outer data at a stopped disc. Keep the original mark names,
the connections of exposed arcs and the sides of all completed
cycles. For a fixed assignment of the other sections its norm is
the supremum over the full finite set of assignments before
imposing compatibility. The following requirements apply also
to restrictions of that table after further exploration.
\begin{enumerate}[leftmargin=1.65em]
\item In a buffered decomposition the expectation contracts
the child sections with the actual joint law. For fixed histories
and counts, this contraction is bounded by the product of their
bounds times a fixed constant. If the largest count of exposed
tips is \(K\), the total absolute comparison weight is at most
\(C_D e^{-c D K^2}\) for collar depth \(D\) sufficiently large.
The real formula after summation is the original normalized
density. Weights of the marked boxes are included in these
comparisons.
\item The local angular evolution acts linearly on the bounded
sections in the enlarged shape variables. Given a bound \(M\)
on the descendant data, its centered continuation for duration
\(Z\), \(1<\Re Z<2\), at real anchor \(T\) with
\((1+|Z|)e^{-T}\) sufficiently small, costs at most
\[
             C M e^{Ck^2+CT}(1+|Z|)^{k/2+1}
\]
in the angular \(L^2\) norm at \(k\) tips. Use the cap measure
at two tips. The same local evolution can restart at this
complex anchor for bounded duration in a disc about \(3/2\)
with small complex center and rotation changes. Its additional
cost is \(C e^{Ck^2+CT}\) on smaller shape patches, independent
of \(\Im Z\), with counts never increasing during the restart.
The real evolution has uniqueness. These bounds include all
terminal sections.
\item One unit of real smoothing in the protected disc pairs the
angular functions with densities of \(L^2\) cost at most
\(C_D e^{C k^2}\). Use this estimate also for the bounded
table contractions and the terminal one-mark continuation.
The coefficients of \(k^2\) in these costs are chosen before
the exterior collar depth \(D\). Displacement radii and the
starting time may depend on \(D\).
\end{enumerate}

\begin{proposition}\label{localprop}
With these local bounds on a stable tree the completed
expectation satisfies \eqref{domain}--\eqref{type}.
\end{proposition}
\begin{proof}
Work upwards. At a nontrivial incoming slot write \(z=x+\ii y\).
Take \(T=x-3\), \(Z=3/2+\ii y\), then restart for duration
\(W=3/2\). On \eqref{domain} the first smallness condition
holds for a sufficiently late start. Implement the variable center
and rotation only during the bounded second step. Thus the
displacement radius does not shrink as \(|y|\) increases.
On smaller parameter discs the Cauchy series and the triangle
inequality in \(L^2\) give an \(L^2\) bound on the pointwise
supremum. This order matters because the chart and the final
angles are obtained from the same history. By uniqueness on
real rectangles and analytic continuation the two-step expression
depends only on \(Z+W\). The overlapping rectangles give one
continuation on the indicated domain.

After real smoothing, the transition chart acts on the small
group by its leading similarity plus an error \(O_D(e^{-x})\)
in the normalized positions. The difference identity above gives
the same estimate for descendant differences. A finite covering
of the possible leading angles and scales suffices. Including
the empty state, the resulting bound at \(k\) tips is
\[
                C_D M e^{Ck^2+Cx}(1+|y|)^{k/2+2}.
\]
The factor \(M\) is paid once by linearity in the initial
section. Apply this argument also at terminal vertices.

When contracting the children, the leading scale powers in
their normalizations cancel the chart factors for that scale.
Keep the primary factors of the descendants. For \(b\) children
and maximum tip count \(K\), the count-dependent part of the
bound is at most
\[
  C_D\exp\left[-(cD-Cb)K^2+
         (K/2+2)\sum_{e=1}^b\log(2+|y_e|)\right].
\]
Choose \(D\) after the child costs are known. Completing the
square and summing over \(K\) gives the new factor in
\eqref{type}. This choice is possible successively up to the
root because the tree is finite. Group identities are retained
in each contraction, including for a completed cycle with no
external label. Agreement with the real density follows at fixed
real scales before continuation. Finally the actual positions
are recovered by sums of path differences. In normalized units
these are polynomials in descendant ratios with bounded fixed
coefficients. Substitute them into the smaller patches before
performing any spectral extraction. Compactness gives a finite
cover and the stated product estimate.
\end{proof}

\section{An explicit smooth cutoff}\label{win}

We use probability notation for deterministic convolutions.
Let \(U_j\) be independent uniforms on \([0,c/j^2]\), where
\(c=6/\pi^2\), and let \(W_j\) be independent uniforms on
\([0,1/8]\), independent also of the \(U_j\). Put
\[
 D=-2+\sum_{j\ge1}U_j,\qquad V=1+\sum_{j=1}^8 W_j,\qquad
 G(s)=\mathbf E e^{sD},\quad B(s)=\mathbf E e^{sV}.
\]
For the sum \(S_N\) of \(N\) independent copies of \(V\)
independent of \(D\), take
\[
                    \varphi_N(\lambda)
                    =\mathbf P(D\le\lambda\le D+S_N).
\]
This window is one on \([0,N-2]\) and zero outside
\([-2,2N-1]\). Its transform is
\begin{equation}\label{kernel}
 K_N(s)=\int e^{s\lambda}\varphi_N(\lambda)\,\dd\lambda
             =G(s)\frac{B(s)^N-1}{s}.
\end{equation}
The value at zero is removable. For a uniform variable of width
\(b\) starting at zero the transform has modulus at most
\(e^{b\max(\Re s,0)}\min(1,2/(b|s|))\).
The first \(c'\sqrt{|s|}\) factors in \(G\) thus give
\begin{equation}\label{dec}
 |G(s)|\le C\exp(\max(-\Re s,-2\Re s)-c_0\sqrt{|s|}).
\end{equation}
Fourier inversion gives a smooth density for \(D\), hence smooth
windows. The derivatives in \eqref{winop} are essential. For
example \(t e^{-\rho t}\) becomes
\(e^{-\rho t}(t\varphi_N(\rho)-\varphi_N'(\rho))\).

\subsection{Extracting a finite band}

Set \(Z(w)=A+w+3\log(1+w)\) for \(\Re w\ge0\) with \(A\)
large enough. The image lies in \eqref{domain} and
\(\Gamma=Z(\ii\R)\) is oriented upwards. The derivative has
positive real part and modulus at most four. The imaginary part
is strictly increasing along each vertical line. At fixed
imaginary part of \(Z\), its real part grows at derivative
\(|Z'|^2/\Re Z'\) with the real part of \(w\). Thus the images
of the vertical lines sweep the region to the right of \(\Gamma\).

Fix the passive times real. Let \(R_H\) be the remainder after
subtracting the finite sum in \eqref{exp}. In the right half-plane,
\[
 |R_H(Z(w))|\le C_H
  \exp[-H\Re Z(w)+C(1+|w|)^{1/4}].
\]
Indeed multiply by \(\exp(HZ(w)-(1+w)^{1/4})\).
The real-ray estimate and \eqref{type} bound the two boundary
rays of each quadrant, since on the imaginary axis
\(\Re Z=O(\log(2+|w|))\). The interior has exponential type.
Apply the quadrant maximum principle, damping first by
\(\exp(-\epsilon e^{\mp3\pi\ii/8}w^{3/2})\) in the upper and
lower quadrants and then letting \(\epsilon\downarrow0\).

For fixed \(N,t\) take \(H>2N\). Moving the integral of
\(R_H(z)K_N(z-t)\) rightwards along \(Z(R+\ii\R)\) gives zero.
Indeed the kernel there is bounded for large \(R\) by
\(C_{N,t}\exp((2N-1)\Re z-c_0\sqrt{|z-t|})\), which controls
the horizontal connectors as well. For each remaining exponential
polynomial move back to the line \(\Re z=A\). Equation~\eqref{dec}
beats each fixed polynomial on the connecting segments. Fourier
inversion gives
\begin{equation}\label{filter}
 Q_N F(t)=\frac1{2\pi\ii}\int_\Gamma F(z)K_N(z-t)\,\dd z .
\end{equation}
The powers \(z^j\) yield the derivatives of \eqref{winop}.

More generally for a fixed smooth test \(g\) with compact support
and the same square-root transform decay up to an exponential
of its support, integration against its bilateral transform gives
\(\sum a_{\rho j}(-\partial)^j g(\rho)\). In particular choose a
smooth plateau \(\psi\) around a single rate \(\rho\), supported
in an isolating interval. Convolve a slightly larger interval than
the plateau with a rescaled translate of the density of \(D\).
The functions \(\psi(\lambda)(\rho-\lambda)^j/j!\) isolate the
individual coefficients. Polynomial multiplication preserves the
needed decay by Cauchy's estimate on unit circles. These identities
are finite on each compact rate range. Their contour integrals
are holomorphic in the remaining slots by \eqref{type}, so the
identities continue successively in those slots. Fixed integrals
commute by absolute convergence. This gives joint coefficients
without differentiating any nonuniform error term.

\section{Uniformity at unrelated speeds}\label{faces}

Split \eqref{filter} using the two terms in \eqref{kernel}. The
kernel \(-G(z-t)/(z-t)\) yields \(F(t)\) by closing to the
right. The orientation is clockwise and the residue is \(-F(t)\).
The quadrant argument with \(H=0\) applies to \(F\) itself by
boundedness on the real ray. First do this with real spectators,
then continue the identity. The error operator has kernel
\[
                   G(z-t)B(z-t)^N/(z-t)
\]
with the factor \(1/(2\pi\ii)\) understood. On \(\Gamma\),
\[
 |B(z-t)|\le e^{v+\max(v,0)}
           \min(1,16/|z-t|)^8\le C_1 e^{-\Re t},
             \qquad v=\Re(z-t).
\]
Indeed \(e^{2\Re z}=O((1+|\Im z|)^6)\). For late \(t\)
in a fixed strip the distance to \(\Gamma\) is bounded below.
By \eqref{dec} the remaining kernel is bounded by
\(C e^{2\Re t-c\sqrt{|\Im z|}}\).
We need this decay to be usable when a different time is
arbitrarily large and real. The factor \(e^{C x_e}\)
in \eqref{type} prevents a direct application.

\begin{lemma}\label{facelemma}
For every subset \(J\) of contour slots and for all remaining
times in late strips,
\[
 |F(z_J,t_{J^c})|\le
 C\exp\left(K\sum_{j\in J}\log^2(M+|\Im z_j|)\right),
             \qquad z_j\in\Gamma .
\]
\end{lemma}
\begin{proof}
First remove exponential type in all slots. Write \(w_i=u_i+\ii v_i\).
For \(M\ge3\) and large \(K\), put
\[
 H(\mathbf w)=F\big((Z(w_i))_i\big)
                   \prod_i\exp[-K\log^2(M+w_i)] .
\]
It is bounded on the real orthant and bounded in modulus by
\(C\exp(C\sum_i u_i)\) on the product of right half-planes.
Here the real part of the squared logarithm differs from
\(\log^2|M+w_i|\) by a bounded term.

With real nonnegative spectators, the quadrant principle gives
boundedness in one slot \(w_i\), with a constant possibly
depending on those spectators. Cauchy's formula from the imaginary
axis now applies at \(w_i=a>0\) to
\(H e^{-\delta w_i}/(1+w_i)\) for \(\delta>0\).
The kernel is integrable against the boundary bound. Continue
the formula in all spectators and then in \(a\) to \(\Re a>0\).
For \(\Re a\ge1\), Cauchy--Schwarz applied to
\((1+\ii v)^{-1}\) and \((\ii v-a)^{-1}\) bounds the result by
\(C\exp(C\sum_{j\ne i}u_j)\). For \(0\le\Re a\le1\) the original
bound suffices. Consequently
\(H e^{-2\delta w_i}/(1+\epsilon w_i)\) is bounded in that
half-plane for fixed spectators and \(\epsilon>0\).
Its boundary supremum is bounded by the same spectator bound
independently of \(\epsilon,\delta\). The bounded half-plane
maximum principle and then \(\epsilon,\delta\downarrow0\)
remove \(u_i\) from the exponential type. Repeat with this
improved bound in every slot.

Undoing the damping still costs logarithm squared at a real
evaluation. For a subset \(I\) of evaluated slots apply one
real forward difference of length in \([0,1]\) in each
\(w_i,\ i\in I\), to the undamped function \(F\circ Z\).
At real arguments a difference removes the entire zero-rate
term, which is constant by boundedness. The uniform expansion
through the first gap gives exponential decay in that slot.
The other differences each cost at most a factor two in this
bound. Taking the geometric mean gives the mixed bound
\(C\exp(-\eta\sum_{i\in I}u_i)\) for some common \(\eta>0\).
Apply the preceding damping argument to the mixed difference
multiplied by \(\exp(\eta\sum_{i\in I}w_i)\). The constants
are uniform in the steps.

In each evaluated slot telescope from \(w_i=\ii v_i\) by unit
steps and one final fractional step. Its imaginary part is bounded
when \(Z(w_i)\) lies in the stipulated strip. In the expanded
product every slot away from the starting face carries a difference.
The decay \(e^{-\eta u_i}\) makes the sums converge even with
the residual \(\exp(K\log^2(M+|w_i|))\) cost. Only the contour
slots retain that cost, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
For a nonempty set \(J\) of error kernels the lemma and the
square-root decay bound the corresponding product integral by
\(C_h\prod_{j\in J}\epsilon_{N_j}(t_j)\).
Expansion of the product of evaluations and errors proves
\eqref{error}. In any slot use \(Q_4\) and the differences
\(Q_{2N}-Q_N\) for \(N=4,8,16,\ldots\). Each difference is
a difference of error operators. Its support is contained in
\([N-2,4N-1]\). Beyond a fixed late threshold the error bounds
are summable uniformly in each index, even after multiplying
them over any subset of slots. This proves absolute normal
convergence of the series of finite bands. Derivatives of fixed
order follow on smaller strips by Cauchy's formula.

To identify a coefficient after some slots have already been
extracted, keep their isolating plateaus fixed in the integrals.
The same kernel estimates apply to the remaining slots, with
constants depending on those fixed tests. In a remaining slot
take \(N\) more than two above the desired rate cutoff. The
error is then of strictly smaller order on the real ray than
every requested term. Uniqueness of finite exponential-polynomial
asymptotics identifies the joint contour coefficients with
successive real extractions. This also proves order independence.
\end{proof}

\section{Products and the scope of reconstruction}\label{interpret}

\subsection{Finite coefficients at a cut}

At a fixed grade \(\lambda=(\rho,k)\) let \(C_{\lambda,j}(X,Y)\)
be the coefficient of \(t^j e^{-\rho t+\ii k\theta}\) between
compatible tests. An endpoint can include other marks and holes
which have already been filled. Keep the partition of the marks
and the identities of the blocks crossing the cut. Quotient each
side by the annihilator of all tests on the other side under
\(C_{\lambda,0}\). Suppose this pairing has finite rank
\(r_\lambda\) and translations of the endpoint tests are
admissible, as in the ordinary radial construction \cite{R}.
Translation of the gap multiplies by the known exponential
and translates the polynomial. Thus every higher coefficient
descends to the same quotient, by translating the opposite
endpoint and comparing polynomial coefficients.

Choose a nonsingular \(r_\lambda\)-square minor on the two sides.
Its inverse supplies dual endpoint bases. Inserting this resolution
at an edge gives the scalar contraction through that grade.
Iterate on a finite tree because each fixed operation uses a
finite number of tests. The minimal dimension for all these
pairings is \(r_\lambda\), since any smaller factorization would
contradict the minor. Restricted families may have smaller rank.

Write \(N_\lambda\) for the generator of polynomial translation
after removal of the exponential. It is nilpotent because the
degree is bounded at this rate. The edge insertion for a window
\(\varphi\) is
\begin{equation}\label{insertion}
 e^{-\rho t+\ii k\theta}e^{tN_\lambda}
                  \varphi(\rho I-N_\lambda).
\end{equation}
Only a finite Taylor polynomial of \(\varphi\) is used. Expanding
gives the factor \(N_\lambda^j/j!\) against the derivative
\((-\partial_\rho)^j(e^{-\rho t}\varphi(\rho))\), exactly
\eqref{winop}. Consecutive empty collars add their times and
angles and multiply their windows. Thus two finite cutoffs
cannot simply be replaced by one of them.

\subsection{Compatibility with the conformal action}

There is a useful interpretation when the separated stress
contours obey the Ward identities, including the mutual pole
\(c/(2(z-w)^4)+2T(w)/(z-w)^2+\partial T(w)/(z-w)\).
Enlarge the tests to include finitely many separated contours and
take the same quotient with all enlarged probes. A mode \(L_m\)
is the contour against \(z^{m+1}\dd z/(2\pi\ii)\). Moving it
across the cut gives \(L_{-m}\) on the other side in reciprocal
coordinates. It therefore respects the radical and changes
\((\rho,k)\) to \((\rho-m,k-m)\). The conjugate action changes
the spin to \(k+m\). Swapping two nested contours and taking the
mutual residue gives
\[
 [L_m,L_l]=(m-l)L_{m+l}+
       \frac c{12}(m^3-m)\id_{\{m+l=0\}}I .
\]
The conjugate modes have the same relation and mixed modes
commute when their mutual residue vanishes. The dilation identity
on coefficients is
\[
 C_{\lambda,j}((L_0+\bL_0)X,Y)
      =\rho C_{\lambda,j}(X,Y)-(j+1)C_{\lambda,j+1}(X,Y).
\]
Thus the convention in \eqref{insertion} corresponds to
\(N_\lambda=\rho I-L_0-\bL_0\) in this interpretation.
These are identities at a fixed grade. The convergence theorem
applies to the completed ordinary scalar and does not require
a summability assertion for stress contours.

\subsection{Uniqueness away from the collision}

On a connected region of separated configurations, real
analyticity propagates equality from any open set of late
configurations. Here is a useful precise local criterion.
Suppose each real coordinate of a mark admits a continuation
to a fixed complex neighborhood on a small product box of
real positions, with a uniform bound while the others are real.
Rescale to a smaller cube. The tensor Chebyshev coefficients
are \(O(e^{-c\max_i |k_i|})\) by moving the cosine contour in
one coordinate of largest degree. The polynomial number of
indices at each maximum is absorbed on a smaller product of
ellipses, giving joint real analyticity. For intrinsic cluster
verdicts a sufficient one-mark test is a sum of holomorphic
shell contributions at count \(K\) with costs \(Ce^{C'K^2}\)
against comparison weights \(C_D e^{-cDK^2}\) on this same
neighborhood, with \(cD>C'\). Uniform convergence gives the
required continuation. The verdict must follow the original
clusters throughout the motion. A test of the order in which
an exploration deletes arcs need not have this invariance.

In particular two crossed four-point functions in this class
with the same full tested coefficients agree for small
separations by Theorem~\ref{thm}, hence on the space of ordered
distinct plane points, which is connected. This is a uniqueness
statement given the actual coefficients including their
logarithmic parts. It gives no numerical conditioning estimate.

The order of summation is important. A real semigroup can even
be trace class for every positive time while its individual
spectral projections are very large. On the direct sum of
two-dimensional blocks take generators
\[
                -nI+\begin{pmatrix}0&1\\0&-e^{-n^2}\end{pmatrix},
                     \qquad n\ge1 .
\]
The trace norm of a block exponential is bounded by
\((2+t)e^{-nt}\) since
\((1-e^{-\delta t})/\delta\le t\). An individual spectral
projection has norm at least \(e^{n^2}\).
Accordingly the series proved here is a sum of completed finite
bands. It implies neither operator-norm convergence nor absolute
summability of individual matrix entries. Replacing a subtree by
another test requires the product estimate for the resulting
completed scalar as well.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing this manuscript. The checks
by AI agents were informal.

\end{document}